\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=150mm,textheight=231mm,centering]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={First-order parity observations of rational Collatz cycles with at most five repeated blocks},
 pdfauthor={MoZiling8},pdfsubject={Research preprint, version 1.0.0},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\calR}{\mathcal R}
\newcommand{\calB}{\mathcal B}
\newcommand{\supp}{\operatorname{supp}}

\allowdisplaybreaks[1]
\title[First-order parity observations of rational Collatz cycles]{First-order parity observations of rational\\ Collatz cycles with at most five repeated blocks}
\author{\NoCaseChange{MoZiling8}}
\date{December 28, 2026 (UTC). Preprint, version 1.0.0}
\begin{document}
\begin{abstract}
A positive rational cycle of the shortcut Collatz map has a common
reduced denominator $Q$. We form the sum of its entries and, for each
cyclic shift of the parity word, the sum over positions marked by a one.
Let $Q_1$ be the least common denominator of these readings. For primitive
words of length $n$ formed from a fixed number $l$ of powers, with
$1\le l\le5$ and total base and connector length $o(n)$, we prove
$\liminf (\log_2 Q_1)/n\ge 1/l$. For four asymptotically equidistant
joins we obtain $\log_2(Q/Q_1)=o(n)$. A local normalization modulo two
recovers distinct rotations of the original word. In the fourfold case
we use these rotations to rule out an alternating cancellation that
survives differencing both inputs. An explicit family has
$\log_2 Q=n+O(1)$ and loses half the exponent under the total alone.
Adding shifts one and two recovers its full denominator.
\end{abstract}
\maketitle

\section{What survives a parity observation?}

A positive rational number with odd denominator is called odd if its
reduced numerator is odd. The shortcut Collatz map sends $x$ to
$(3x+1)/2$ on odd inputs and to $x/2$ otherwise. On a cycle
$(x_i)_{i\in\Z/n\Z}$ write $s_i$ for the parity of $x_i$. Consider the
$n+1$ rational numbers
\begin{equation}\label{read}
 \sum_i x_i,\qquad \sum_i x_i s_{i+t}\quad(0\le t<n).
\end{equation}
FC6 of the Goldbach Collatz project~\cite{FC} asks whether integral
readings force an integral cycle. Intersections of up to
$\lfloor\log_2 n\rfloor$ parity tests recover the full denominator
\cite{Tags}. Single tests can miss a factor of five at length 465
\cite{FC}.

Write $Q$ for the common reduced denominator of the entries and $Q_1$
for the least common denominator in \eqref{read}. We take primitive
words $s$ of least cyclic period $n$ with $K=\sum_i s_i>0$ and
$D=2^n-3^K>0$. Each determines a positive rational cycle.

\begin{theorem}\label{main}
Fix $1\le l\le5$. Suppose a sequence of such words with $n\to\infty$
can, up to rotation, be written as
\begin{equation}\label{blocks}
 s=W_1^{b_1}E_1\cdots W_l^{b_l}E_l,\qquad
 \sum_{a=1}^l(|W_a|+|E_a|)=o(n),
\end{equation}
where each $W_a$ is nonempty, $b_a$ is a positive integer and $E_a$
may be empty. All these data may vary with $n$. Then
\[
 \liminf_{n\to\infty}\frac{\log_2 Q_1}{n}\ge\frac1l .
\]
If $l\le3$, or if $l=4$ and the successive cyclic distances between
power starts are $n/4+o(n)$, then
$\log_2(Q/Q_1)=o(n)$.
\end{theorem}

In particular the readings detect nonintegrality eventually along
every sequence in the theorem. We obtain no uniform effective starting
length. The unrestricted FC6 question and the Collatz conjecture
remain open.

\subsection*{Relation to earlier results}
The rational-cycle parametrization is classical~\cite{Lag}.
Periodic dictionaries~\cite{Dict} and counts of shift mismatches
\cite{Shift} give bounds for cycle denominators. In a related half-turn
problem, \cite{Half} treats parity words differing from their half-turn
in exactly four positions. Our four joins can each contain many
differences. For \eqref{blocks} with any fixed $l$, the earlier
denominator theorem~\cite[Theorem 1]{Prior} gives
\begin{equation}\label{prior}
 \liminf (\log_2 Q)/n\ge 1/l .
\end{equation}
Its normalization agrees with ours since $2^n>3^K$. The divisibility
$Q_1\mid Q$ gives an upper bound on $Q_1$. To transfer \eqref{prior}
we must also control what disappears from the readings.

The shift-rank observation in \cite{Rank} uses orthogonality modulo a
missed prime. We keep the entire missed divisor, localize the weights
near the joins, and normalize each resulting column at the prime two.
With at most five columns, exponential loss forces a one-dimensional
rational kernel. The moving gcd theorem of Grieve and Wang~\cite{GW}
then puts the joins near a fixed rational grid. Four grid sites require
a separate argument using the undifferenced parity word. On larger
grids a count of nonzero Fourier coefficients pays for the loss of one
frequency. We give the precise argument below.

\section{Arithmetic and a separating example}\label{sec:arith}

Extend $s$ periodically to $\Z$, and set $P_0=0$ and
$P_{i+1}-P_i=s_i$. Thus $P_{i+n}=P_i+K$. Put
\[
 F_i=\sum_{j=0}^{n-1}s_{i+j}2^j3^{K-P_{i+j+1}+P_i},
 \quad F=F_0,\quad d=\gcd(D,F),\quad w_i=F_i/d .
\]
Rotation gives $2F_{i+1}=3^{s_i}F_i+Ds_i$. Since $\gcd(D,6)=1$,
all $\gcd(D,F_i)$ equal $d$. Hence $x_i=F_i/D=w_i/Q$ with $Q=D/d$,
and every $w_i$ is a unit modulo $Q$. The recurrence modulo two shows
that $w_i$ has parity $s_i$ and gives the asserted cycle. Conversely,
composition around a cycle gives $Dx_i=F_i$. Define
\begin{equation}\label{loss}
 T=\sum_i w_i,\qquad T_t=\sum_i w_i s_{i+t},\qquad
 M=\gcd(Q,T,T_0,\ldots,T_{n-1})=Q/Q_1 .
\end{equation}

All ensuing congruences with powers of 2 and 3 in denominators are in
$\Z[1/6]$ modulo divisors of $D$. The sequences
$u_i=3^{P_i}2^{-i}$ and $v_i=1/u_i$ are periodic modulo $D$.
We have $w_i\equiv w_0u_i\pmod Q$. Write $F^*$ for the numerator
of the reversed word. Summing $2u_{i+1}=(1+2s_i)u_i$ and
$v_{i+1}-v_i=(1-4s_i/3)v_i$ gives
\begin{equation}\label{reverse}
 2^n\sum_i u_i\equiv4F^*,\qquad
 3^K\sum_i v_i\equiv4F\pmod D .
\end{equation}
Indeed $F^*=2^{n-1}\sum_i s_i u_i$ and $F=3^{K-1}\sum_i s_i v_i$.
In particular $\gcd(Q,T)=\gcd(Q,F^*)$.

\begin{proposition}\label{ex}
Let $A=00110$, $B=10100$, $P=10001$ and $s=AP^{h-1}BP^{h-1}$
for $h\ge1$. Then $n=10h$ and
\[
 \log_2 Q=10h+O(1),\qquad \log_2\gcd(Q,T)=5h+O(1),\qquad
 \gcd(Q,T,T_1,T_2)=1 .
\]
\end{proposition}

\begin{proof}
A repetition count divides $\gcd(10h,4h)=2h$, so the shorter period
would be a multiple of five. The aligned block $A$ occurs once, proving
primitivity. Set $X=32^h$, $Y=9^h$, $L=(X-Y)/23$. For a finite word
$V$ write $F(V)$ for its unscaled numerator and $|V|_1$ for its weight.
Using $F(VW)=3^{|W|_1}F(V)+2^{|V|}F(W)$ and the block numerators
$20,7,19$ gives
\[
 D=X^2-Y^2,\qquad F=19D/23+9^{h-1}(Y-12X).
\]
Thus $d\mid 23\cdot143$ since $\gcd(X,D)=1$ and $12^2-1=143$.
Reversing and rotating gives the example of \cite[Section 5]{Prior}
with exceptional blocks $01100$ and $00101$. Their numerators are
$10$ and $28$. The new numerator is $L[19(X+Y)+23Y]$. The bracket
is coprime to $23(X+Y)$ since $X\equiv Y\ne0\bmod 23$ and
$\gcd(X,Y)=1$. Hence $\gcd(D,F^*)=L$, and
\[
 L/d\le M_0:=\gcd(Q,T)=\gcd(Q,L)\le L .
\]

Assume $M_0>1$, so $h\ge2$. Modulo $M_0$, the weight ratio between
block starts is $\rho=9/32$, with $\rho^h=1$ and
$\sum_{j=0}^{h-1}\rho^j=L/32^{h-1}=0$. For $t=1,2$ define
\[
 b_t(V,W)=\sum_{i=0}^4 2^{-i}3^{|V[0:i]|_1}(VW)_{i+t}
\]
using the prefix of length $i$ and indexing from zero. The all-$P$
word contributes zero modulo $M_0$. Each replacement changes its own
block and the preceding block, with entrance weights $1,\rho^{-1}$.
These pairs are disjoint. For $V=A,B$ together, the corrections are
\[
\begin{array}{c|ccc}
 t &\sum_V(b_t(V,P)-b_t(P,P))&
 \rho^{-1}\sum_V(b_t(P,V)-b_t(P,P))&T_t/w_0\bmod M_0\\ \hline
 1&9/4&-2/3&19/12\\
 2&7/4&-4/3&5/12
\end{array}
\]
Consequently $12(4T_2-T_1)\equiv w_0\pmod{M_0}$, which proves the
gcd assertion. The logarithmic estimates follow from the bounds on
$d$ and $M_0$.
\end{proof}

For the reversed family $Q=23(X+Y)$. Hence \eqref{blocks} with
$l=2$ and Theorem~\ref{main} show that $1/2$ is attained for $Q_1$.
We make no optimality claim for the four- or five-block constants.

\section{Localizing the weights while retaining the original tags}
\label{sec:local}

Let $E$ act by $(Ef)_i=f_{i+1}$. Take $R\ge1$ integral and distinct sites $t_a$ in
cyclic order with successive gaps greater than $4R$. For one site
the gap is $n$. Fix a nonempty finite list of pairs $(p_b,k_b)$
with $p_b\ge1$, $0\le k_b\le p_b$, and $m=\sum_b p_b\le R$.
We require the interval
\begin{equation}\label{cover}
 [t_a+R,t_{a+1}-R+m)
\end{equation}
to agree with a periodic word of a listed period and weight per period.
Read all intervals on the periodic extension. A period need not be
minimal. The same pair can serve several intervals. Define
\[
 C=\prod_b(E^{p_b}-1),\quad
 L=\prod_b(2^{p_b}E^{p_b}-3^{k_b}),\quad
 V=\prod_b(3^{k_b}E^{p_b}-2^{p_b}).
\]
For $I=[-R,R]\cap\Z$, the outputs $Cs,Lu,Vv$ vanish outside the
windows $t_a+I$, using reduction modulo $D$ for the weights. Indeed,
a whole stencil from $i$ through $i+m$ between windows lies in one
periodic region, so the matching factor annihilates the input there.

Choose integers $h_a$ and put
\[
 H=R+m+\max_a|P_{t_a}-h_a|,\qquad W=6^H,\qquad
 \mu_a=2^{-t_a}3^{h_a}.
\]
For $-R\le j\le R+m$ write
$y_{a,j}=2^{-j}3^{P_{t_a+j}-h_a}$, so $u_{t_a+j}=\mu_a y_{a,j}$.
For $j\in I$ let
\[
 A_{a,j}=W(Ly_a)_j,\qquad B_{a,j}=(Cs)_{t_a+j},\qquad
 Z_{a,j}=W(V(1/y_a))_j ,
\]
and extend the three outputs by zero. Both $Wy_{a,j}$ and $W/y_{a,j}$
are positive integers at most $36^H$. The coefficient norms of $L,V$
are at most $5^m$ in $\ell^1$. Thus $A,Z$ have integer entries of
absolute value at most $36^H5^m$.

Let $\calR$ have first row $U$ and remaining rows $R_t$, where
\[
 U_a=\sum_j A_{a,j},\qquad R_{t,a}=\sum_j A_{a,j}s_{t_a+j+t}
 \quad(0\le t<n),\qquad c_a=\sum_j Z_{a,j}.
\]
The essential point is that $R_t$ uses $s$ itself. From
\eqref{loss} and \eqref{reverse} we get two distinct congruences
\begin{equation}\label{transfer}
 \calR\mu\equiv0\pmod M,\qquad
 \sum_a \mu_a^{-1}c_a\equiv 4W V(1)F/3^K\pmod D .
\end{equation}
In the first, a shift of $u$ simply reindexes the original readings
after multiplication by $w_0$. In the second, summing $Vv$ multiplies
the sum of $v$ by $V(1)$. This second identity holds on the full modulus
even when the first one holds only on a divisor.

\begin{lemma}\label{local}
Call site $a$ active if $B_a\ne0$. Inactive sites have $A_a=Z_a=0$,
and at least one site is active. At each active site there is an index
$j_a$ such that
\begin{align*}
 \max\supp A_a=\max\supp B_a&=j_a,\qquad
 |B_{a,j_a}|=1,\qquad A_{a,j_a} B_{a,j_a}<0,\\
 \nu_2(A_{a,j})&\ge H+1-j,\qquad
 \nu_2(U_a)=H+1-j_a,\qquad c_a\ne0 .
\end{align*}
Here $\nu_2(0)=+\infty$.
\end{lemma}

\begin{proof}
Continue the right periodic word to the left, denoting it by $\bar s_a$
in local coordinates. The last $m$ letters $R,\ldots,R+m-1$ agree.
If $B_a=0$, the nonzero constant coefficient of $C$ recovers all
previous letters down to $-R$ by backward recursion. Hence both
weight filters vanish. If $Cs$ vanished everywhere, one periodic
region and the recurrence with nonzero end coefficients would force
a period at most $m<n$ globally.

For an active site take the last discrepancy $j_a$ with $\bar s_a$.
Continue weights $\bar y_a$ backwards from the same value at $R+m$,
using the letters $\bar s_a$. Then $L\bar y_a=0$. At $j_a$ we have
$\bar y_{a,j_a}=3^\sigma y_{a,j_a}$ with
$\sigma=s_{t_a+j_a}-\bar s_{a,j_a}=\pm1$. All later weights agree.
The constant coefficients of $C,L$ have the same sign, which gives
the support and sign claims. At every $j$ the difference
$W(y_{a,j}-\bar y_{a,j})$ has valuation at least $H+1-j$, since
a difference of two powers of three is even in $\Z_2$, also for
negative exponents. Equality holds at $j_a$. The coefficient of
$E^e$ in $L$ is divisible by $2^e$, with odd constant coefficient.
Thus $A_{a,j_a}$ is the unique term of least valuation in $U_a$.

For $c_a$, continue the left period to the right and match reciprocal
weights at $-R$. A first letter discrepancy $i$ exists by activity,
and $i\ge -R+m$ by \eqref{cover}. The first reciprocal difference,
scaled by $W$, occurs at $i+1$ with valuation $H+i+2$. At any $k$
the corresponding lower bound is $H+k+1$. The coefficient of $E^e$
in $V$ is divisible by $2^{m-e}$ and the leading coefficient is odd.
The first output at $i+1-m\in I$ therefore has strictly lower valuation
than every later output. This proves $c_a\ne0$.
\end{proof}

\begin{lemma}\label{rank}
After deleting inactive columns let $\calR$ have $r$ columns and
rational rank $b$. Then $r\le2^{b-1}$, and any set of at most three
columns is independent. If $b=r$, then
\[
 M\le r!\big((2R+1)36^H5^m\big)^r .
\]
\end{lemma}
\begin{proof}
Divide column $a$ by $2^{H+1-j_a}$. By Lemma~\ref{local} the result
is integral and reduces modulo two to $(1,E^{t_a+j_a}s)^{\mathsf T}$,
with the rotation written down the column. These columns are distinct
by disjointness and primitivity. Their binary span has dimension at
most $b$ by reduction of minors. At most $2^{b-1}$ of its vectors
have first coordinate one. No one, two or three of the columns sum to
zero over the binary field. In the full-rank case apply the adjugate
of a nonsingular square submatrix of the original matrix to
\eqref{transfer}. Every $\mu_a$ is a unit, so $M$ divides the determinant.
The entry bound gives the claim.
\end{proof}

\subsection*{Passing from powers to windows}
On any subsequence in \eqref{blocks} we can pass to a further one on
which every power length divided by $n$ converges. Absorb powers with
zero limiting proportion into the connectors. At least one power
remains. Put a site at the start of each remaining power, use their
base periods and weights, and take $R$ to be one plus the sum of the
remaining base lengths and enlarged connector lengths. Then $R=o(n)$,
the gaps are bounded below by a positive multiple of $n$, and
\eqref{cover} holds. Indeed $R-m$ covers every connector. Taking
$h_a=P_{t_a}$ gives $H=o(n)$.

In particular, for $l\le3$ Lemma~\ref{rank} gives $\log_2 M=o(n)$
on every such further subsequence. This proves the claim on the
whole sequence, since a subsequence with $M\ge 2^{\eta n}$ for some
$\eta>0$ would contradict it. Together with \eqref{prior} this proves
Theorem~\ref{main} for $l\le3$.
\section{Four equally spaced sites}\label{sec:four}

\begin{theorem}\label{four}
Under \eqref{cover} let $n=4N$, $K=4J$, $t_a=aN$, $h_a=aJ$
for $0\le a<4$, and $N>4R$. Put $X=2^N$, $Y=3^J$ and
$\calB=4(2R+1)36^H5^m$. Then
\begin{align*}
 \gcd(M,X-Y)&\le\calB,&\gcd(M,X+Y)&\le\calB,\\
 \gcd(M,X^2+Y^2)&\le\calB^2,& M&\le\calB^4.
\end{align*}
\end{theorem}

The three factors of $D$ are odd and pairwise coprime. Write
$\lambda=Y/X$, so $\mu_a=\lambda^a$. For the quadratic factor we
have $\lambda^2\equiv-1$. If a row of $\calR$ is $r$, set
$x=r_0-r_2$, $y=r_1-r_3$. Then $\gcd(M,X^2+Y^2)$ divides
$x^2+y^2\le\calB^2$ by \eqref{transfer}. Failure of the bound would
force equality of each pair of opposite columns. This contradicts
Lemmas~\ref{local} and~\ref{rank}, also when some columns are inactive.

For $\eps\in\{1,-1\}$, failure of the bound for $X-\eps Y$ gives
the exact integer identities
\begin{equation}\label{ident}
 \sum_a\eps^a U_a=0,\qquad \sum_a\eps^a R_{t,a}=0\quad(0\le t<n).
\end{equation}
Indeed $\lambda\equiv\eps$ on that factor and each sum has absolute
value at most $\calB$.

\begin{lemma}\label{split}
Suppose \eqref{ident} holds on a grid of $g$ sites $aN$ with
$n=gN$, $N>4R$ and $\eps^g=1$. One may pad unused sites with zero
arrays provided the three filtered outputs are supported in the
listed windows. Then
\begin{equation}\label{outer}
 \sum_{a\bmod g}\eps^a A_{a,j}B_{a+h,k}=0
 \qquad\text{for all }j,k,h.
\end{equation}
In particular $\eps=1$ is impossible.
\end{lemma}

\begin{proof}
Apply $C$ to the shift variable $t$ in the second identity. For an
array use its Laurent polynomial, for instance
$A_a(z)=\sum_j A_{a,j}z^j$. Group terms by the displacement
$hN+k-j$. The intervals of radius $2R$ around the centers $hN$
are disjoint modulo $n$. Thus for each $h$,
$\sum_a\eps^a A_a(z^{-1})B_{a+h}(z)=0$. Multiplying by $\xi^h$
and summing over $h$ yields
\begin{equation}\label{fourier}
 \left(\sum_a\eps^a\xi^{-a}A_a(z^{-1})\right)
 \left(\sum_a\xi^a B_a(z)\right)=0\qquad(\xi^g=1).
\end{equation}
For each $\xi$ one whole factor vanishes in $\C[z,z^{-1}]$. Thus
we may select the coefficients at $-j$ and $k$ in the two factors
separately and multiply them. Fourier inversion gives \eqref{outer}.
For $\eps=1$ take $h=0$ and $k=j=\max_a j_a$ over active sites.
All nonzero terms are negative by Lemma~\ref{local}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{four}]
Only $\eps=-1$ remains. Suppose $\gcd(M,X+Y)>\calB$. All four
sites must be active by \eqref{ident} and Lemma~\ref{rank}. Their
last indices $j_a$ coincide, say at $j_*$. Otherwise divide the
alternating relation by the smallest column power of two and reduce
modulo two. A nonempty set of at most three distinct normalized
columns would sum to zero.

\smallskip
\noindent\emph{Opposite tags agree.}
We first show $B_0=B_2$ and $B_1=B_3$. If either equality fails, the
second factor of \eqref{fourier} is nonzero at both $\xi=\pm i$.
The first factor then gives $A_0=A_2$ and $A_1=A_3$. Write
$\bar y_a$ for the right continuations in Lemma~\ref{local}. Equality
of two $A$ arrays implies equality of $y_a-\bar y_a$ for those two
sites, by backward recursion with $L$ and the last $m$ zero values.
At each $j$, multiplying by $2^j$ gives equal differences of powers
of three. For a nonzero difference, its sign and 3-adic valuation
determine the order and smaller exponent, then the other exponent.
A zero difference gives ratio one. Thus the ratios $y_a/\bar y_a$
are equal for the two sites. Taking successive quotients recovers
the letter differences from the right continuations. Applying $C$
gives equality of the two $B$ arrays, as claimed.

\smallskip
\noindent\emph{All four tags agree.}
At $\xi=1$ equation \eqref{fourier} gives
$A_0+A_2=A_1+A_3$. Backward recursion with $C$ gives common
discrepancies of the letters from their right continuations.
Consequently $y_{a,j}/\bar y_{a,j}=3^{d_j}$ is independent of $a$.
Recursing with $L$ now yields
\[
 (3^{d_j}-1)\sum_a(-1)^a\bar y_{a,j}=0 .
\]
When $d_j\ne0$, clearing the common power of two and any negative
powers of three gives an equality of two sums of two powers of three.
There is no carry in base three, even at a repeated exponent. The
two exponent multisets agree, so the alternating sum of reciprocals
also vanishes. When $d_j=0$ the reciprocal differences vanish separately.
In both cases
\[
 \sum_a(-1)^a(1/y_{a,j}-1/\bar y_{a,j})=0 .
\]
Applying $V$ and summing gives $\sum_a(-1)^a c_a=0$. Reduce the
second congruence of \eqref{transfer} modulo the full $X+Y$. It gives
$X+Y\mid V(1)F$. By coprimality with the other factors of $D$,
\[
 \gcd(Q,X+Y)=(X+Y)/\gcd(X+Y,F)\mid V(1).
\]
Since $0<|V(1)|\le 5^m$, this contradicts the supposition.

\smallskip
\noindent\emph{The two pairs differ.}
At $\xi=-1$ equation \eqref{fourier} gives $\sum_a A_a=0$.
Combining with the first row of \eqref{ident} shows that
\begin{equation}\label{pairs}
 U_0+U_2=U_1+U_3=0 .
\end{equation}
For either pair $a,a+2$ the exponent difference $d_j$ above is common
within the pair. Write $\bar y_{a,j}=2^{-j}3^{b_{a,j}}$. The sum
or difference of the two scaled discrepancies has the form
\[
 W2^{-j}(3^{d_j}-1)(3^{b_{a,j}}\pm3^{b_{a+2,j}}).
\]
Both parentheses are even in $\Z_2$. Using the divisibilities of
the coefficients of $L$ gives
$\nu_2(A_{a,j}\pm A_{a+2,j})\ge H+2-j$.
At $j_*$ only the constant term of $L$ contributes and $|d_{j_*}|=1$.
If the two exponents $b$ there had the same parity, the plus
parenthesis would be $2$ modulo four. The plus sign would attain
the lower bound at $j_*$ alone, contrary to \eqref{pairs}. Thus the
exponents have opposite parity and the minus sign attains the bound
at $j_*$ alone.

Put $P(z)=(A_0(z)-A_2(z))/2^{H+2-j_*}$ and
$S(z)=(A_1(z)-A_3(z))/2^{H+2-j_*}$. Both are integral Laurent
polynomials reducing to $z^{j_*}$ modulo two. Squaring before
reducing gives
\begin{equation}\label{norm}
 G_0(z)=\tfrac12(P(z)^2+S(z)^2)\in\Z[z,z^{-1}],
 \qquad G_0(z)\equiv z^{2j_*}\pmod2 .
\end{equation}
Indeed the square of $z^{j_*}+2B(z)$ differs from $z^{2j_*}$ by a
multiple of four.

Return to the original shift rows of \eqref{ident}. Apply
$1-E^{2N}$ to these rows as functions of $t$. For
$f=(1-E^{2N})s$ we have $E^{2N}f=-f$, and after division by the
common power of two the resulting identity is
$(P(E)-E^NS(E))f=0$. Multiplication by $P(E)+E^NS(E)$ gives
$2G_0(E)f=0$. Cancel two over the integers and reduce modulo two.
By \eqref{norm}, $E^{2j_*}f=0$ modulo two. This is impossible since
$s$ is primitive, $f$ takes values in $\{0,\pm1\}$, and a cyclic
shift is invertible.
\end{proof}

\subsection*{Why the original rows matter}
Let $A=011110$, $B=110011$, $C'=001100$, $D'=100001$ and
$P=(A\,1000)(B\,0000)(C'\,1110)(D'\,1111)$. In $P^{21}$ replace
the six letters at offsets $0,210,420,630$ by $B,A,D',C'$,
respectively. The resulting primitive word has $n=840$, $K=420$.
For period data $(40,20)$ and $R=46$, the alternating sum of the
$U_a$ is zero and all alternating shift rows vanish after applying
the tag filter $E^{40}-1$.

Here is a direct check on the readings. Put $q=2^{210}+3^{105}$ and
$H_t=2^{40}T_{t-40}-3^{20}T_t$. Then $q\mid Q$ and
$\gcd(q,T)=q/181$. The counts of nonzero residues modulo $q$ are
\[
\begin{array}{c|ccc}
 \text{reading}&T_t&H_t&H_{t+40}-H_t\\ \hline
 \text{number of shifts}&840&714&0 .
\end{array}
\]
Even modulo $q/181$, exactly $838$ original shifts are nonzero.
The full test gives $M=1$. This example illustrates the loss caused
by filtering both inputs. The finite computations in this paper can
be reproduced with the accompanying programs~\cite{Code}.

\section{Exponential loss forces a rational grid}\label{sec:grid}

\begin{proposition}\label{grid}
Suppose \eqref{blocks} holds with $l\le5$ and $M\ge2^{\eta n}$ for
some fixed $\eta>0$ along a subsequence. Pass to a further subsequence
and use the sites of Section~\ref{sec:local}. After rotation there
are $r\in\{4,5\}$ active sites, a fixed even $g\ge6$ dividing $n,K$,
and fixed integers
\[
 0=l_0<\cdots<l_{r-1}<g,\qquad \gcd(g,l_1,\ldots,l_{r-1})=1 .
\]
With $N=n/g$, $J=K/g$ we have
\[
 t_a=l_aN+o(n),\qquad P_{t_a}=l_aJ+o(n),\qquad
 M\mid b(2^N+3^J)
\]
for some nonzero integer $b$ depending on the word, with
$\log_2|b|=o(n)$.
\end{proposition}

\begin{proof}
Fix the active indices and rotate to $t_0=0$. Take $h_a=P_{t_a}$.
Each entry and each fixed-order minor of $\calR$ has absolute value
at most $2^{o(n)}$. Lemma~\ref{rank} forces $r=4$ or $5$ and rank
$r-1$. Take $r-1$ independent rows and their vector of signed maximal
minors $(b_0,\ldots,b_{r-1})$. The adjugate identity applied to these
rows with column zero moved to the right gives
\begin{equation}\label{cof}
 b_0\,3^{P_{t_a}}2^{-t_a}\equiv b_a\pmod M .
\end{equation}
If $b_0=0$, all $b_a$ vanish by the size bound, a contradiction.
If another $b_a$ vanishes, the unit in \eqref{cof} forces the same
conclusion. Hence each $b_a$ is nonzero.

\smallskip
\noindent\emph{Limiting positions.}
Pass to limits of $K/n$ and of all $(t_a/n,P_{t_a}/n)$. Write
$\kappa=\lim K/n$. Fix $a>0$ and set
\[
 x=3^K2^{-n},\qquad y=3^{P_{t_a}}2^{-t_a}.
\]
Suppose $(1,\kappa)$ and $\lim(t_a/n,P_{t_a}/n)$ are linearly
independent over $\Q$. For every fixed $(p,q)\in\Z^2\setminus\{0\}$
one of the valuations at 2 and 3 of $x^p y^q$ has absolute value
comparable to $n$. Hence its logarithmic height is comparable to $n$,
as is $\max(h(x),h(y))$. Here $h(a/b)=\log\max(|a|,|b|)$ in lowest
terms.

Use the moving gcd theorem~\cite[Theorem 3.1]{GW}, as in
\cite[Lemma 4]{Prior}, with places $\{\infty,2,3\}$ and the two
coprime linear polynomials $X-1,b_0Y-b_a$. Their coefficients have
height $o(n)$. Neither evaluation vanishes eventually, since $D>0$
and $h(y)$ is of order $n$. The exceptional alternative of a finite
union of small-height translates of proper algebraic subgroups would
give a fixed nontrivial monomial of height $o(n)$ on an infinite
subsequence. Indeed some subgroup recurs infinitely often and a
nonzero character is trivial on it. This contradicts the valuation
bound. The other alternative gives, on an infinite subset, a logarithmic
gcd outside these places smaller than any prescribed positive multiple
of $\max(h(x),h(y))$. But both values are integral outside these places
and divisible there by $M$ by \eqref{cof} and $M\mid D$. Taking a
sufficiently small multiple contradicts $\log M\ge\eta n\log 2$.

It follows that each limit vector is $(l_a/g)(1,\kappa)$ for a rational
number $l_a/g$. Choose the least common denominator $g$. Macroscopic
gaps give the strict order and $g\ge r$. Minimality gives the stated
gcd condition.

\smallskip
\noindent\emph{Exact divisibility.}
Temporarily write $n=gN+n_0$, $K=gJ+k_0$ with both remainders
in $[0,g)$. Put
\[
 \lambda=3^J2^{-N},\quad \beta=3^{k_0}2^{-n_0},\quad
 z_a=3^{P_{t_a}-l_aJ}2^{-(t_a-l_aN)} .
\]
Then $h(z_a)=o(n)$ and modulo $M$ we have $\beta\lambda^g=1$ and
$b_0 z_a\lambda^{l_a}=b_a$. Choose fixed nonnegative integers $e_a$
with $\sum_a e_a l_a=1+vg$ for an integer $v\ge0$. Such a combination
exists by generation modulo $g$. Multiplying the congruences gives
\[
 \left(\prod_a(b_0z_a)^{e_a}\right)\lambda
 \equiv\beta^v\prod_a b_a^{e_a}\pmod M .
\]
Clear powers of two and three to write $b\lambda\equiv b'\pmod M$
with nonzero integers $b,b'$ of absolute value at most $2^{o(n)}$.
We have never divided by a minor modulo $M$. Taking $g$th powers
gives $3^{k_0}(b')^g\equiv2^{n_0}b^g\pmod M$. This must be an
integer equality by the size bounds. The valuations at 2 and 3 give
$g\mid n_0,k_0$, so both remainders vanish. Therefore $b'/b=\eps$
with $\eps=\pm1$, $\eps^g=1$, and $M\mid b(2^N-\eps3^J)$.

\smallskip
\noindent\emph{Moving the windows.}
First remove inactive sites. Where $Cs$ vanishes throughout a window,
the recurrence for $C$ propagates the adjacent period across the
window, starting from $m$ consecutive known letters. In the gap between
successive active windows $Cs$ vanishes throughout, so the same
argument merges any consecutive inactive regions. Now move each
active center to $l_aN$, increasing $R$ by the largest absolute
displacement. Each enlarged window contains its old window, and
\eqref{cover} still holds between successive enlarged windows.
There is no new support of $Cs$ in the added margins. Take
$h_a=l_aJ$ and note that $H=o(n)$ since the change in prefix weight
is at most the displacement. Pad the unused grid sites with zeros.

Put $M'=M/\gcd(M,b)$. It still has exponential size and
$\lambda\equiv\eps\pmod{M'}$. The first congruence in \eqref{transfer}
gives \eqref{ident} on this grid, since the row sums are bounded in
absolute value by $2^{o(n)}$. Lemma~\ref{split} rules out $\eps=1$,
so $g$ is even. If $g=4$, all four sites are active, and
Theorem~\ref{four} gives $\log_2 M=o(n)$, a contradiction.
\end{proof}

In the asymptotically equidistant four-block case all four sites would
have to be active. Their limiting positions have least common
denominator four. Proposition~\ref{grid} thus proves the stronger
loss estimate in Theorem~\ref{main} without any initial divisibility
or weight alignment assumption.

\section{The remaining frequencies}

\begin{lemma}\label{count}
Let $g\ge6$ be even, and let $G\in\Q[z]$ have degree less than $g$.
Suppose its coefficient support $S$ contains zero, generates
$\Z/g\Z$, and has size $r=4$ or $5$. If $G(-1)\ne0$ and $d_*$
counts the $g$th roots of unity where $G$ is nonzero, then
$(d_*-1)r\ge g$.
\end{lemma}

\begin{proof}
The span of cyclic shifts of the coefficient vector has dimension
$d_*$ by Fourier diagonalization. For background on support and
shift bounds see \cite{FHX}. Starting with one translate of $S$,
continue choosing translates that intersect the union and add a new
point. If this were impossible before full coverage, then the union
would be invariant under every element of $S-S$, contradicting
generation. Each new shift is linearly independent of the previous
ones by its new coordinate. Thus
\[
 g\le r+(d_*-1)(r-1),\qquad
 d_*\ge\left\lceil (g-1)/(r-1)\right\rceil .
\]
This suffices for $g\ge r^2$. For smaller even $g\ge6$, comparison
with $1+\lceil g/r\rceil$ leaves the six rows below. If the target
fails, at least one number in the last column must be a period.
\[
\begin{array}{cc|c|c}
 r&g&1+\lceil g/r\rceil&\text{forced period}\\ \hline
 4&6&3&2\\
 4&10&4&2\\
 5&6&3&2\\
 5&8&3&2\\
 5&12&4&4\text{ or }6\\
 5&16&5&4
\end{array}
\]
Indeed order two is present, and rationality makes each primitive
order occur as a whole group of $\varphi(e)$ frequencies. With room
for at most two frequencies only orders one and two fit. At $g=10$
orders five and ten each cost four. At $g=12$ at most one of orders
three, four and six fits beside order two, and order twelve costs
four. At $g=16$ neither order eight nor sixteen fits beside order two.
Fourier inversion gives the period bounds by taking least common
multiples of the orders. A period $p\mid g$ requires $g/p\mid r$,
which fails in every listed case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The stronger assertions were proved above. Suppose along a subsequence
that $(\log_2 Q_1)/n\le1/l-\delta$ for a fixed $\delta>0$. By
\eqref{prior}, eventually $M\ge2^{\delta n/2}$. Apply
Proposition~\ref{grid}, using the final grid normalization. Write
$X=2^N$, $Y=3^J$, $D_-=X+Y$, $D'=D/D_-$ and set
\[
 G(z)=\sum_{a=0}^{r-1}c_a z^{l_a},\qquad x=X/Y>1.
\]
Lemma~\ref{local} gives exactly $r$ nonzero coefficients of absolute
value at most $2^{o(n)}$. The second identity in \eqref{transfer} gives
\begin{equation}\label{Grel}
 G(x)\equiv4W V(1)F/3^K\pmod D .
\end{equation}

We claim $G(-1)\ne0$. Otherwise $D_-\mid V(1)F$ by \eqref{Grel}.
Evaluating the homogeneous quotient $D'$ at $X\equiv-Y\bmod D_-$
gives $\gcd(D_-,D')\mid g$. Comparing valuations at each prime yields
\[
 \gcd(Q,D_-)\mid\gcd(D_-,D')\,\frac{D_-}{\gcd(D_-,F)} .
\]
Indeed if the valuations of $D_-,D',F$ are $a,c,f$, the required
inequality is
$\min(a,\max(0,a+c-f))\le\min(a,c)+\max(0,a-f)$.
Thus $\gcd(Q,D_-)\le g|V(1)|$. As $M\mid Q$ and $M\mid bD_-$,
we get $M\le |b|g|V(1)|\le 2^{o(n)}$, a contradiction.

Let $H_0=\gcd(G,z^g-1)$ be monic, of degree $g-d_*$. It belongs
to a fixed finite set of integral polynomials. After division by
$H_0$ the two polynomials are coprime over $\Q$. Taking the resultant
gives $A,B\in\Z[z]$ and $c\in\Z\setminus\{0\}$ with
\[
 A G+B(z^g-1)=cH_0,\qquad \log |c|=o(n).
\]
Indeed the degrees are bounded and the Sylvester matrix has entries
of absolute value at most $2^{o(n)}$.

Evaluate at $x$. Both $G(x)$ and $x^g-1$ vanish modulo $d=\gcd(D,F)$
by \eqref{Grel} and $D=X^g-Y^g$. Hence $d$ divides the nonzero
integer $cY^{g-d_*}H_0(X/Y)$, whose absolute value is at most
$2^{(g-d_*)N+o(n)}$. We use $\log_2 D=n+o(n)$ from
\cite[Lemma 3]{Prior}. Since $M\mid bD_-$, it follows that
\[
 \log_2 Q\ge d_*N-o(n),\qquad
 \log_2 Q_1\ge(d_*-1)N-o(n).
\]
Lemma~\ref{count} gives $(d_*-1)/g\ge1/r\ge1/l$, the desired
contradiction.
\end{proof}

\subsection*{Where the argument stops}
For six active sites the binary rank bound allows a two-dimensional
kernel. For example, start with $((0101)^3(0110)^3)^{31}$ and
replace $01$ by $10$ at positions $124a$ for $0\le a<6$.
With period data $(24,12)$, $R=26$ and $t_a=124a$, $h_a=P_{t_a}$, the six
columns are active and the vectors
$(1,-1,0,1,-1,0)$ and $(0,1,-1,0,1,-1)$ are in the kernel
\cite{Code}. Lemma~\ref{rank} gives rank at least four, hence exactly
four. Here $M=1$. This example limits the cofactor argument in
Proposition~\ref{grid} and leaves the six-block inequality undecided.

\subsection*{Contributions and verification}
MoZiling8 selected the problem and research directions, posed successive
questions and requested checks, a literature search and publication.
OpenAI Codex (GPT-6) developed the mathematical arguments and examples,
wrote and ran the verification programs, reviewed related literature
and generated most of the text. The same AI system performed the
internal checks. No independent human verification of the proofs,
peer review or formal verification is claimed. The computations test
examples and identities. The asymptotic proof uses no search results.

\end{document}